\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\area}{\operatorname{area}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\title{A sharp nine-point bound for pseudointegral polygons\\with one interior lattice point}
\author{Zackary Loevseth\\\small Independent research}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(P\) be a bounded convex two-dimensional rational polygon with
exactly one interior lattice point, whose Ehrhart counting function
agrees with a single polynomial at every positive integer. We prove
that its boundary contains at most nine lattice points, without
restriction on its denominator or number of sides. This extends the
known nine-point bound for triangles and improves the previously
established general bound of eleven. The proof uses the weighted
edge-length identity for the primitive lattice polar and a
height-by-height divisibility condition obtained by projecting
boundary offsets onto primitive frequencies. If ten or more boundary
points exist, a long lattice base forces exactly two polar heights.
Counts at two dilations and a double-area estimate then contradict
the required horizontal displacement of the upper polar chain.
The classical lattice triangle attains nine; equality is not
classified here. The universal argument is a paper proof, separate
from the exact finite diagnostic and auxiliary arithmetic checks.
\end{abstract}

\section{Introduction}
A rational polygon \(P\subset\R^2\) is called
\emph{pseudointegral} if its Ehrhart function
\(E_P(t)=|tP\cap\Z^2|\) is polynomial rather than merely
quasipolynomial. Its denominator \(d\) is the least positive integer
such that \(dP\) has integral vertices. Write \(b(P)=|\partial P\cap\Z^2|\)
and \(i(P)=|\operatorname{int}(P)\cap\Z^2|\), with interior taken in
the plane. Throughout, polygons are bounded and convex of dimension two.

For \(i(P)=1\), the classical lattice sharp bound is nine;
the question for rational pseudointegral polygons is more subtle
because the denominator can be arbitrarily large. Bohnert
\cite[Classification 5.7 and Remark 5.9]{bohnert} classified the
cases through denominator 17 and raised the general question.
McAllister and Williford \cite[Theorem 1.1]{mw} proved the nine-point
bound for all rational pseudointegral triangles with one interior
lattice point, also excluding seven boundary points in that
triangular class. Their equality family includes unbounded
denominators~\cite[Theorem 1.3]{mw}.
Lis \cite[Theorem 4.10]{lis} established the uniform bound eleven
for the general polygon and explicitly asked whether it can be
improved to nine. Work of Bohnert and Springer \cite{bs} also
relates boundary and interior counts for rational polygons with
denominator-dependent bounds.

\begin{theorem}\label{thm:main}
Let \(P\subset\R^2\) be a bounded convex rational polygon of dimension
two with \(i(P)=1\). If \(E_P(t)\) agrees with one polynomial for
all positive integers \(t\), then
\[
 b(P)\le9 .
\]
The bound is attained by a lattice polygon.
\end{theorem}

Our argument uses the fan identities from Lis's paper,
the primitive polar structure already known for this class
\cite[Corollary 5.6]{bohnert}, and the standard analytic
nonvanishing theorem for Dirichlet characters.
A finite search is reported separately as a diagnostic; it supplies
no premise of Theorem~\ref{thm:main}.

\section{Polar identities}\label{sec:polar}
Translate the unique interior lattice point to the origin by an
integral translation; at dilation \(t\in\Z_{>0}\) this is a lattice
translation by \(t\) times the translating vector, preserving counts.
Write \(b=b(P)\), \(d\) for the denominator, and let
\[
 Q=\{u\in\R^2:u\cdot x\le1\text{ for all }x\in P\}
\]
be the polar (with this sign convention).

The polynomial condition and \(i(P)=1\) give
\begin{equation}\label{eq:pick}
 2\area(P)=b,\qquad b(tP)=tb\quad(t\in\Z_{>0}).
\end{equation}
These are the pseudo-integral criteria in \cite[Theorem 1.4]{lis}.
For clarity, polynomial agreement on positive multiples of \(d\)
and Pick's formula on \(dP\) fix the polynomial's constant
term at 1 and its quadratic coefficient at \(A=\area(P)\).
If its linear coefficient is \(c\), rational Ehrhart reciprocity
gives \(A-c+1=i(P)=1\), so \(c=A\).
The reciprocity boundary difference is \(2At\), proving
\eqref{eq:pick}.

Every edge of \(P\) has a primitive integral outward normal
with support value one, as in \cite[Corollary 5.6]{bohnert}.
Here is also an elementary verification of the direction needed.
Write \(n_i\) for each primitive outward normal, \(c_i>0\) for
its rational support, and \(\lambda_i>0\) for its lattice length,
the length in units of the edge's directed primitive integral
tangent. Equation~\eqref{eq:pick} at \(t=d\) and half-open edges
with integral endpoints give \(\sum_i\lambda_i=b\).
For \(t\equiv1\pmod d\), a nonintegral \(c_i\) implies that
the entire line of that dilated edge has no lattice point;
an integral \(c_i\) gives \(t\lambda_i+O(1)\) points along the
half-open segment, since the line contains a translate of
a primitive rank-one lattice. Comparing \eqref{eq:pick} along
this progression and dividing by \(t\) proves that all \(c_i\)
are integral: any missing positive length would strictly reduce
the limit. Triangulating from 0 gives
\(\sum_i c_i\lambda_i=2\area(P)=b=\sum_i\lambda_i\).
Since each \(c_i\) is a positive integer, all equal one.
In particular, \(Q\) is a lattice polygon with primitive
vertices and the origin in its interior.

Use only actual edges of \(Q\), joining consecutive extreme
vertices in counterclockwise order. For such an edge \([u,v]\),
write
\[
 v-u=\ell e,\qquad h=\det(u,e),
\]
where \(e\in\Z^2\) is primitive and \(\ell>0\) its integral
lattice length. The height \(h\) is a positive integer. Its dual
vertex of \(P\) is \((e_y,-e_x)/h\), with exact denominator \(h\)
by primitivity. Thus \(d\) is the least common multiple of the
heights. Let \(L_h\) denote the sum of lattice lengths of all
edges of \(Q\) of height \(h\).

\begin{lemma}[Polar length identities]\label{lem:identities}
For such \(P,Q\),
\begin{equation}\label{eq:weighted}
 \sum_h\frac{L_h}{h}=12-b,
\end{equation}
and
\begin{equation}\label{eq:div}
 h\mid L_h \quad\text{for every occurring height }h .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Weighted identity.}
Take the cyclic primitive rays \(a_j\) from \(dP\) as in
\cite[Remarks 4.3--4.4]{lis}. Consecutive rays have determinant
one and all vertex rays of \(P\) occur. With cyclic indices,
put \(c_j=\max_{u\in Q}u\cdot a_j\) and
\(\lambda_j=\det(a_{j-1},a_{j+1})\), so that
\(\lambda_j a_j=a_{j-1}+a_{j+1}\).
For \(m\) rays, the fan identities of
\cite[Theorems 4.7--4.8]{lis} give
\[
 \sum_j\frac{c_{j-1}+c_{j+1}}{c_j}=3m-b,\qquad
 \sum_j\lambda_j=3m-12 .
\]
Subtracting, the numerator
\(c_{j-1}+c_{j+1}-\lambda_jc_j\) vanishes wherever the
support function is linear across \(a_j\). At a vertex ray,
let \(u,v\) be the governing \(Q\)-vertices immediately
before and after that ray. This numerator is
\[
 (v-u)\cdot a_{j+1}=\ell ,
\]
because \(v-u=\ell e\), \(a_j=(e_y,-e_x)\) and
\(\det(a_j,a_{j+1})=1\).
The corresponding \(c_j=h\), proving \eqref{eq:weighted}.

\emph{Endpoint offsets.}
Use orientation-preserving unimodular coordinates on \(Q\)
separately for each oriented edge, sending its primitive
direction \(e\) to \((1,0)\).
Its endpoints have the form \((a,-h),(a+\ell,-h)\).
The residues \(a,a+\ell\bmod h\) are units by primitivity
of both endpoints. In the dual coordinates on \(tP\) the
corresponding vertex is \((0,-t/h)\), with incoming and
outgoing counterclockwise primitive tangents
\((h,a)\) and \((h,a+\ell)\), respectively.
Along the incoming line, the forward parameter \(\mu\)
from the vertex yields a lattice point exactly when
\[
 h\mu\in\Z,\quad a\mu-t/h\in\Z,
 \qquad\text{equivalently}\qquad
 \mu\equiv t a^{-1}/h\pmod 1 .
\]
The outgoing line gives the same form with \(a+\ell\).
The inverse is modulo \(h\); at \(h=1\) both offsets are zero.
The shear stabilizing \((1,0)\) changes \(a\) by a multiple of
\(h\), so these residues are well-defined.

On an oriented half-open segment \([x,y)\) of lattice
length \(l\), let \(\delta,\delta'\in[0,1)\) be the forward
parameter offsets from \(x,y\) to the first lattice point
on its line. Its count is \(l+\delta'-\delta\): the first
lattice points forward from the two endpoints differ by
that many lattice steps. The half-open convention also
applies when an endpoint is integral or the segment has
no lattice point. Lengths and offsets are unchanged by
unimodular changes of coordinates.
The sum of lengths on \(tP\) is \(tb\), since it is \(db\) at
\(t=d\) where all endpoints are integral, and scales linearly.
Thus summing count minus length over the boundary and using
\eqref{eq:pick} gives
\begin{equation}\label{eq:offset}
 \sum_{h>1}F_h(t)=0,\qquad
 F_h(t)=\sum_{a\in(\Z/h\Z)^\times}m_h(a)
      \left\{\frac{t a^{-1}}{h}\right\}.
\end{equation}
Here braces denote fractional part and \(m_h(a)\) counts
starts minus ends of height-\(h\) edges at residue \(a\),
in the coordinates just described. The signs are incoming
offset minus outgoing offset at the dual vertex, so the
start contributes positively. We have \(\sum_a m_h(a)=0\).

\emph{Frequency separation and odd characters.}
Descend through the occurring heights, proving \(F_h=0\)
identically and \(h\mid L_h\). For \(h>2\), suppose the
higher contributions have been removed.
With \(\zeta=\exp(2\pi i/h)\) and \(j\) a unit modulo \(h\),
multiply \eqref{eq:offset} by \(\zeta^{jt}\) and average
over \(t=1,\ldots,d\).
A smaller period \(h'<h\) need not divide \(h\); nevertheless
the sum over its repeated shifts vanishes because
\(\zeta^{jh'}\ne1\) and
\((\zeta^{jh'})^{d/h'}=1\). Every height divides \(d\).
For the remaining height \(h\), substituting \(t\equiv ak\bmod h\)
and summing the geometric progression gives
\[
 \sum_{t=0}^{h-1}
 \left\{\frac{t a^{-1}}{h}\right\}\zeta^{jt}
 =-\frac{1}{1-\zeta^{ja}} .
\]
Taking imaginary parts of the averaged identity therefore
gives
\[
 \sum_a m_h(a)\cot(\pi ja/h)=0\quad(j\in(\Z/h\Z)^\times).
\]
Multiply by any odd character \(\chi\) of the unit group
modulo \(h\) and sum in \(j\). Substituting \(j\mapsto ja\)
in the inner sum gives
\[
 \left(\sum_a m_h(a)\chi(a)^{-1}\right)
 \left(\sum_j\chi(j)\cot(\pi j/h)\right)=0.
\]
Extend \(\chi\) by zero on nonunits. The second factor is
\((2h/\pi)L(1,\chi)\), by the symmetric partial fraction
expansion of the cotangent \cite[DLMF 4.22.3]{dlmf},
grouping integer terms by residue and pairing the signs
using oddness. The symmetric cutoffs in each fixed residue
progression differ from a common cutoff by finitely many
terms tending to zero. Nonprincipal characters have bounded
partial sums, so the series at 1 converges.
Dirichlet's nonvanishing theorem \cite[Theorems 3.10--3.11]{kedlaya}
applies to every nonprincipal character, including imprimitive
ones: reducing to the inducing primitive character introduces
only additional Euler factors \(1-\chi^*(p)/p\), which are
nonzero. An odd character is nonprincipal. Hence the
first factor vanishes for every odd character.
Character orthogonality gives \(m_h(a)=m_h(-a)\).

Since \(h>2\), no unit equals its negative. Pairing opposite
units yields
\[
 \sum_a a\,m_h(a)\equiv0\pmod h .
\]
This sum is congruent to \(-L_h\), because every edge's
end residue differs from its start by its lattice length.
Moreover opposite fractional parts in \eqref{eq:offset}
sum to 1 if \(h\nmid t\) and to 0 otherwise.
The sum of masses is zero, so \(F_h(t)=0\) for every \(t\).
This removes the whole height, not merely its primitive
frequencies, and completes the induction. At \(h=2\) the
only unit has zero mass and every edge's length is even.
At \(h=1\) divisibility is automatic.
\end{proof}

\section{A long base forces two heights}\label{sec:base}

Suppose for a contradiction that \(b\ge10\).
By Lemma~\ref{lem:identities}, each nonzero term in
\eqref{eq:weighted} is a positive integer, so there are
at most two distinct heights. An integral \(P\) would
give only height one and at least three units of length,
contrary to \(12-b\le2\).

Let \(C=\operatorname{conv}(P\cap\Z^2)\) be the lattice hull.
It has no lattice point in its two-dimensional interior:
otherwise that point is 0 and the other \(b\) points are
on its boundary, so Pick's formula gives
\(\area(C)=b/2=\area(P)\), forcing \(C=P\), a lattice
polygon. A lower-dimensional hull is not an exception to
this exclusion.

Among the \(b+1\ge11\) lattice points of \(P\), two have
the same residue modulo 3. Their segment contains two
distinct intermediate lattice points, at most one of which
can be interior to \(P\).
A supporting line at an intermediate boundary point
contains the entire segment (the defining inequality is
equal at a strict convex combination). Some edge
therefore contains at least four lattice points.

By the support-one property and a lattice unimodular
change of coordinates, followed by a shear preserving 0,
we may put this edge on \(y=-1\), with its lattice points
exactly \((0,-1),\ldots,(N,-1)\), where \(N\ge3\).
We call it the base. No lattice point can lie in \(P\) at
integer height \(Y\ge1\): the triangle with that point
and the integer base segment has a section at \(y=0\)
of length \(NY/(Y+1)>1\), giving a lattice point interior
to \(C\), a contradiction.
On row \(y=0\), only \((-1,0),(0,0),(1,0)\) are possible
lattice points, as a point farther out would force an
extra interior lattice point between it and 0.
Because \(P\) has no lattice point below its base,
we have \(N\ge b-3\ge7\).

In the polar, call the base normal \(u_0=(0,-1)\).
Writing \((x,y)\) for coordinates in \(Q\), we have
\begin{equation}\label{eq:polarhalf}
 y\ge-1,\qquad y\ge Nx-1 .
\end{equation}
Let the horizontal extrema of \(Q\) be \(A,-B\), with
\(A,B>0\) integers. Assume \(A\ge B\), since the primal
change \((x,y)\mapsto(-x-Ny,y)\) preserves the base and
interchanges the polar horizontal extents.
The section of \(P\) on \(y=0\) is exactly \([-1/B,1/A]\).
If \(H>0\) is the maximum \(y\)-coordinate of \(P\),
the triangle with the integer base and a highest point
gives
\begin{equation}\label{eq:Hbound}
 \frac{NH}{1+H}\le\frac1A+\frac1B\le\frac2B,\qquad
 \frac1H\ge\frac{NB}{2}-1>B .
\end{equation}

Call the polar edges with negative counterclockwise
horizontal step \emph{upper edges}. They correspond
exactly to primal vertices of positive \(y\) and form
the nonempty connected upper chain from \(x=A\) to
\(x=-B\). Every such edge has height at least \(1/H\),
since its positive dual \(y\)-coordinate is a positive
integer divided by its height.
The remaining edges form two lower chains outward from
\(u_0\), including any vertical edges at the extrema.
Indeed, convexity splits the boundary into upper and
lower graphs, with possible vertical edges at the
extrema. By \eqref{eq:polarhalf}, \(u_0\) lies on the
lower graph strictly between the extrema.
For each lower side use local coordinates, reflecting
\(x\) and reversing traversal on the left so that the
outward order is counterclockwise in the local system.
In either coordinate system primitive horizontal steps
\(k\) are nonnegative, with \(k=0\) only possibly on
the final vertical edge, and primal \(y=-k/h\).
The first edge, incident with \(u_0\), has \(k=h\).
On the side of extent \(B\) its height is at most \(B\).

It follows from \eqref{eq:Hbound} that two distinct
heights occur, as \(B\) is less than every upper height.
Write them \(r>s\), with \(s\le B<r\).
By \eqref{eq:weighted}--\eqref{eq:div}, necessarily
\begin{equation}\label{eq:lengthbudget}
 b=10,\qquad L_r=r,\qquad L_s=s,\qquad
 T:=2\area(Q)=r^2+s^2 .
\end{equation}
The area identity follows by triangulation from 0.
All upper edges have height \(r\).
Write \(-q\) for an upper primitive horizontal step
and \(K=\max q=rH\); here \(K\ge1\) and \(K<r\)
by \eqref{eq:Hbound}.

At the meeting point \(u\) of two consecutive oriented
primitive edge directions \(e,f\) in an outward
local chain, let \(p\) be its horizontal coordinate,
let \(k,k'\) be their signed horizontal steps,
and \(D=\det(e,f)>0\). If their heights are \(h,h'\),
then
\begin{equation}\label{eq:junction}
 pD=kh'-k'h .
\end{equation}
This is the direct determinant expansion with
\(h=\det(u,e)\), \(h'=\det(u,f)\).
If \(h=h'\), then \(h\mid D\), since in a unimodular
basis beginning with the primitive vector \(u\), the
second coordinates of \(e,f\) both equal \(h\).
This identity also applies at the junction between a
lower chain and the adjoining upper edge in the local
outward orientation.

Along each lower chain the positive-coordinate ratios
\(k/h\) strictly decrease by \eqref{eq:junction}.
If two consecutive lower edges have the same height,
then \(p\ge k\) and \eqref{eq:junction} gives
\(p\le k-k'\le k\). Therefore equality throughout
forces \(k'=0\). The second edge is terminal vertical,
and a primitive vertical edge at horizontal coordinate
\(p\) has height \(p\). Thus \(p=k=h\), the first of
the two edges has length one and starts at horizontal
coordinate zero, and the pair constitutes the whole
lower chain. This exceptional pair cannot be silently
omitted in an alternation argument.

A terminal vertical edge of height \(r\) is impossible.
At its meeting with the first upper step \(-q\),
\eqref{eq:junction} with \(r\mid D\) gives \(p\mid q\),
but \(p=r>q>0\). Thus the only possible equal-height
pair on a lower chain is an initial \(s\)-edge of
length one followed by a terminal vertical \(s\)-edge.

Each side contains an \(s\)-edge. Otherwise the lower
chain consists of a single \(r\)-edge (the repeated
\(r,r\) pair being excluded), whose step is \(r\)
and length \(\ell\).
At the first upper edge, \eqref{eq:junction} gives
\(r\ell\mid r+q\), impossible for \(0<q<r\).
In particular \(s=L_s\ge2\), with \(A\ge B\ge s\).
The zero row of \(P\) then contains only 0, so \(N=9\)
by \eqref{eq:lengthbudget}. Strengthening
\eqref{eq:Hbound} gives
\begin{equation}\label{eq:cap}
 \frac{r}{K}=\frac1H\ge\frac{9B}{2}-1\ge4B,
 \qquad r\ge4BK .
\end{equation}

\section{At least one lower chain ends in the larger height}
\label{sec:carries}

Assume instead that both lower chains have final
height \(s\). Consider the dilations \(t=ns\)
with \(n=1,3\). By \eqref{eq:cap},
\(tH\le3/4\), so no lattice point of \(tP\) lies
above row zero. Write the base interval of \(P\)
as \([-\alpha,9+\beta]\) with \(0\le\alpha,\beta<1\).
Let \(M_n\) count the nonbase boundary lattice points
of \(nsP\). The integer count of the base is
\(9ns+1+\lfloor ns\alpha\rfloor+\lfloor ns\beta\rfloor\).
Since the total boundary count is \(10ns\),
\[
 M_n=ns-1-\lfloor ns\alpha\rfloor-\lfloor ns\beta\rfloor .
\]
Define the carries
\[
 d_\alpha=\lfloor3s\alpha\rfloor-3\lfloor s\alpha\rfloor,
 \qquad d_\beta=\lfloor3s\beta\rfloor-3\lfloor s\beta\rfloor .
\]
Each belongs to \(\{0,1,2\}\) and vanishes on a side
starting with height \(s\), since that primal base endpoint
has denominator \(s\).
Consequently
\begin{equation}\label{eq:carry}
 M_3-3M_1+d_\alpha+d_\beta=2 .
\end{equation}

We compute this difference using the two primal boundary
arcs rising from the base to \(y=0\). Exclude their
base endpoints, include their row-zero cutoffs, and count
each intervening vertex only once.
There is positive width at every height from the base
up to row zero and no other horizontal face there,
so the two arcs are disjoint. The vertices through
row zero are dual to the successive lower polar edges.
If the last one has negative \(y\), include the part
of the next segment up to row zero on the way to the
first positive vertex. The segment at a junction of
polar edges has a primitive integral normal equal to
the common polar vertex. If that vertex has horizontal
magnitude \(p>0\), consecutive lattice points on the
segment's line therefore differ vertically by \(p\).

First, for the exceptional lower pair \(s,s\) with
the second edge vertical, the primal arc is a segment
from the base to \(y=0\) with vertical spacing \(s\),
whose initial endpoint is integral at \(t=ns\).
It contributes exactly \(n\) points after excluding
the base endpoint, including the top cutoff.
Its contribution to the difference is zero.

All other lower chains alternate heights. Every vertex
dual to an \(s\)-edge is integral at both dilations.
Let \(c\) be the number of such vertices on one side
off the base; they each contribute one for both \(n\).
Every considered segment has a height-\(s\) endpoint
by alternation and the assumption that the last lower
edge has height \(s\). We examine possible additional
lattice points.
\begin{itemize}
\item From a lower \(r\)-edge of step \(k\) to the
following \(s\)-edge, \(p\ge k\) and the scaled vertical
span is at most \(ns\,k/r<k\) by \eqref{eq:cap}.
Anchoring at the integral \(s\)-vertex, there is no
other lattice point, including at the other endpoint.
\item From a noninitial \(s\)-edge of step \(k'\) to
a lower \(r\)-edge (or to the row-zero cutoff of the
last segment), let \(k_0\) be the preceding \(r\)-step.
Then \(p\ge k_0\) and \(k'/s<k_0/r\).
The scaled vertical span is at most
\(ns\,k'/s<ns\,k_0/r<k_0\).
Again the integral \(s\)-vertex allows no further
lattice point.
\end{itemize}
These bounds also exclude any extra contribution of a
nonbase \(r\)-vertex. Only the first segment of a chain
starting with \(s\) remains. If its initial \(s\)-edge
has length \(\ell\), the vertical spacing is \(s\ell\),
and the base endpoint is integral in \(nsP\).

If the chain starts with \(r\) and ends with \(s\), the
off-base contribution is the constant \(c\ge1\), giving
difference \(-2c\le-2\). Adding its carry (at most 2)
gives at most zero.
If it starts with \(s\) and has another \(s\)-edge,
\(c\ge1\). Its first segment ends at a dual lower
\(r\)-vertex strictly below row zero (vertical \(r\) is
impossible). The scaled span is strictly below \(ns\),
so at \(n=3\) it contributes at most two additional
points beyond the initial base endpoint, and the
side difference is at most \(2-2c\le0\).
Its carry is zero.

Finally, if the entire lower chain consists of a single
\(s\)-edge of length \(\ell\), the primal arc up to
row zero has contribution \(\lfloor n/\ell\rfloor\).
Its difference is at most one, attained precisely for
\(\ell=2\) or \(3\); its carry is zero.

Thus each side contributes at most one to the
left side of \eqref{eq:carry}, including its carry.
Both must attain one. Both lower chains are therefore
single \(s\)-edges of lengths in \(\{2,3\}\).
By \eqref{eq:lengthbudget} this forces \(s\le6\),
\(A+B=s^2\), and \(B\ge2s\).
All \(r\)-length then belongs to the upper chain,
whose displacement \(A+B\) is at least \(r\).
But \eqref{eq:cap} now gives
\[
 s^2=A+B\ge r\ge4B\ge8s>s^2,
\]
a contradiction. At least one lower chain ends in
height \(r\).

\section{Bounds on the lower chains}\label{sec:terminal}

Call a lower side \emph{terminal} if its last lower edge
has height \(r\). Let \(X\) be its horizontal extent,
\(k\ge1\) the primitive step of the final \(r\)-edge
(the vertical case was excluded), \(\ell\) its length,
and \(p_0=X-\ell k\) the coordinate immediately before
that edge. At its junction with the first upper step
\(-q\), \eqref{eq:junction} with \(r\mid D\)
gives \(X\mid k+q\).
In particular
\begin{equation}\label{eq:terminal}
 p_0+(\ell-1)k\le q\le K.
\end{equation}

A preceding \(s\)-edge exists since every lower side
contains height \(s\); it has positive step.
If an \(r\)-edge came immediately before that \(s\)-edge,
its step \(k_0\) would satisfy
\(k_0/r>k_s/s\ge1/s\) by strict decrease of ratios.
Then \(k_0>r/s\ge4K\), using \(B\ge s\)
in \eqref{eq:cap}, contradicting \(p_0\le K\).
A consecutive equal \(s,s\)-pair would already terminate
the lower side. Thus the lower chain consists exactly
of an \(s\)-edge followed by an \(r\)-edge.
The first edge has step \(s\), so \(p_0\ge s\).
Together with \eqref{eq:terminal}, this proves
\begin{equation}\label{eq:rlen}
 K\ge s,\qquad \ell\le K-s+1 .
\end{equation}

For a nonterminal side, the total preceding lower
\(r\)-length is at most \(s-1\).
Indeed, if its last \(s\)-edge is vertical then \(X=s\).
The first step is its height, at least \(s\), and can
only be \(s\), leaving no room for an \(r\)-edge.
Otherwise write \(f\) for the final primitive
direction with horizontal step \(k_f\ge1\).
All earlier directions \(e_i\) have positive horizontal
steps, with strictly increasing arguments in a right
half-plane. Hence \(\det(e_i,f)\ge1\).
At the start of the last edge,
\[
 s=\det\!\left(u_0+\sum_i\ell_i e_i,f\right)
   =k_f+\sum_i\ell_i\det(e_i,f).
\]
The earlier lengths total at most \(s-1\), giving the
claimed bound on the \(r\)-length.

A terminal side exists by Section~\ref{sec:carries}.
Using \eqref{eq:cap} and \eqref{eq:rlen} gives
\(r\ge4Bs\ge4s^2\ge16\), and \(K\le r/8\)
because \(B\ge2\). Each side's lower \(r\)-length
is at most \(K\): terminal by \eqref{eq:rlen},
nonterminal by \(s-1\le K\).
The total upper length \(U\) therefore satisfies
\begin{equation}\label{eq:Ubound}
 U\ge r-2K\ge3r/4 .
\end{equation}

\section{A long upper edge and the final contradiction}
\label{sec:final}

In counterclockwise order, let \(e_i,\ell_i\) be
the primitive upper directions and lengths.
By \eqref{eq:junction} and its unimodular-basis
argument, consecutive determinants are divisible by \(r\).
In fact \(r\mid\det(e_i,e_j)\) for all pairs.
Complete \(e_i\) to a unimodular basis. Its consecutive
direction is a multiple of \(e_i\) modulo \(r\);
that multiple is a unit modulo \(r\), since any prime
divisor of it and \(r\) would divide both coordinates
of the next primitive direction. Iterating gives the
divisibility for all pairs, including composite \(r\).
All upper directions have negative horizontal components
and strictly increasing arguments in the corresponding
open half-plane. Therefore \(\det(e_i,e_j)\ge r\)
for \(i<j\).

Close the upper chain by its chord. This is a convex
subpolygon of \(Q\), possibly degenerate if the entire
chain is one edge. Its double area, translating the initial
point to zero and summing successive vertex determinants,
is \(\sum_{i<j}\ell_i\ell_j\det(e_i,e_j)\).
Put \(L=\max_i\ell_i\). It follows that
\[
 T\ge\frac{r}{2}\left(U^2-\sum_i\ell_i^2\right)
 \ge\frac{rU(U-L)}2 .
\]
By \eqref{eq:lengthbudget} and \(r\ge4s^2,\ r\ge16\),
\[
 T=r^2+s^2\le r^2+r/4\le\frac{65}{64}r^2 .
\]
Together with \eqref{eq:Ubound} this implies
\[
 U-L\le\frac{2T}{rU}\le\frac{65}{24}<3.
\]
Since \(U-L\) is integral, \(L\ge3r/4-2\).
In particular,
\begin{equation}\label{eq:long}
 2rL\ge\frac32r^2-4r>T
\end{equation}
for \(r\ge16\), using \(T\le r^2+r/4\).

Fix an upper edge of length \(L\) with primitive direction
\(e\). The linear form \(\phi(v)=\det(v,e)\) has
maximum \(r\) precisely on this edge. For any vertex \(v\)
of \(Q\), the triangle with this edge is inside \(Q\),
so
\[
 L(r-\phi(v))\le T<2rL,\qquad -r<\phi(v)\le r .
\]
Any neighboring edge of height \(r\), in either direction
around \(Q\), has its other endpoint \(w\) satisfying
\(\phi(w)=r-\ell'D\), where \(\ell'\) is its length and
\(D\) is the positive determinant of the consecutive
primitive directions in cyclic order. Since \(r\mid D\),
the strip inequality forces \(\ell'=1\), \(D=r\)
and \(\phi(w)=0\). Primitivity gives \(w=\pm e\).

More generally consider the entire maximal consecutive
block of height-\(r\) edges containing the chosen one.
By propagating the direction congruence modulo \(r\)
along this block, the values of \(\phi\) on its vertices
are divisible by \(r\). The strip restricts these values
to \(0,r\). Because the polygon has actual extreme
vertices, level \(r\) contains exactly the exposed edge's
two endpoints. Level zero has at most the two primitive
possibilities \(e,-e\).
They cannot both lie in \(Q\): by \eqref{eq:polarhalf}
with \(N=9\), both would have vertical coordinates of
absolute value at most one, while one has positive
horizontal coordinate at least one (the upper direction
has nonzero horizontal step), requiring its vertical
coordinate to be at least eight.
Since an \(s\)-edge exists, the maximal block is a proper
path of distinct vertices, of which at most three
are possible. It has at most two edges.

The block contains the complete upper chain and every
adjoining terminal lower \(r\)-edge. Since at least one
side is terminal, there is exactly one upper edge and
exactly one terminal side, whose final \(r\)-edge has
length one as shown above. The total lower \(r\)-length
is at most \(1+(s-1)=s\) and the lower \(r\)-length on
each side is individually at most \(s-1\) (here \(s\ge2\)).
The upper displacement, of primitive step magnitude \(K\),
therefore gives
\begin{equation}\label{eq:displacement}
 A+B=KU\ge s(r-s),
\end{equation}
using \(K\ge s\).

On each lower side the step-to-height ratios begin at one
and decrease, so each primitive step is at most its height.
The total \(s\)-length is \(s\), and the \(r\)-length on
any individual side is at most \(s-1\). Thus
\(A\le s^2+(s-1)r\).
On the other hand \(r\ge4Bs>2s^2+B\) for
\(B\ge s\ge2\): indeed
\(4Bs-2s^2-B\ge B(2s-1)>0\).
Hence \eqref{eq:displacement} gives
\[
 A\ge s(r-s)-B>s^2+(s-1)r ,
\]
the final contradiction. Notice that the bound on the
extent here uses the stronger lower \(r\)-length estimate
obtained \emph{after} controlling the maximal upper block.
The assumption \(b\ge10\) is false, proving the upper
bound in Theorem~\ref{thm:main}.

\section{Sharpness and finite diagnostic}

The lattice triangle with vertices
\((-1,-1),(2,-1),(-1,2)\) has one interior lattice
point. Translating its \(t\)-th dilate by \((t,t)\)
gives \(x,y\ge0\), \(x+y\le3t\).
It follows that its total count is
\((3t+1)(3t+2)/2\), and the three half-open sides
contain \(9t\) boundary points altogether.
At \(t=1\) the sole interior point is the origin.
This is the known lattice equality example, not an
additional new result. Theorem~\ref{thm:main}
does not classify equality; the known triangle result
\cite{mw} and its unbounded-denominator equality family
remain distinct.

\paragraph{A separate bounded diagnostic.}
Before the paper argument, a finite search was
specified for primal quadrilaterals with four primitive
support-one normals in the integer box \([-8,8]^2\),
and exact denominator 18. This concerns neither all
denominator-18 polygons nor all quadrilaterals.
There are 176 primitive nonzero vectors in that box.
A second independent enumeration selected four-element
sets of these vectors in lexicographic order, tested
whether the origin and both remaining normals lie strictly
on the same side of the line through each proposed adjacent
pair, and retained sets with exactly four such supporting
pairs. This characterizes the strict convex quadrilaterals
of normals containing the origin. The exact intersections
of consecutive support lines then determine the primal
vertices. Test integrality at every smaller multiplier to
retain precisely the requested denominator.

Out of 38,630,900 four-element sets, the independent
enumeration found 13,410,684 admissible quadrilaterals
before denominator filtering and 8,400 exact
denominator-18 cases. Integer histograms of the maximum
of the four linear forms on integer points in bounding
boxes for \(36P\) gave boundary counts by level and their
cumulative total counts. This reproduces the earlier
8,400 keys, scaled areas and all 151,200 recorded boundary
values for \(t=1,\ldots,18\). The independent calculation
retains counts for \(t=1,\ldots,36\).
All 40 cases with \(b=10\) and all 72 with \(b=11\)
fail \(2\area(P)=b\): their twice-areas are \(85/9\) and
\(97/9\), respectively. Of the 400 cases passing this
first filter, subsequent failures of the linear boundary
condition first occur at dilation 2 for 48, at 4 for 136,
and at 5 for 216. No case passes all these necessary
tests. The complete negative results, not just selected
examples, are retained. This diagnostic neither proves
nor substitutes for any step of the universal contradiction.

\section{Scope, related work and reproducibility}

The proof uses Lis's fan identities and the established
pseudo-integrality criteria. The support-normal and
integer-hull arguments have antecedents in the work of
Bohnert \cite{bohnert} and McAllister--Williford \cite{mw}.
The analytic cancellation by height is related to
studies of period collapse through singularity baskets
\cite{kw}. In particular, elementary boundary
examples, the known triangle bound, finite-denominator
classification, and Lis's universal bound of eleven are
credited to their sources. No claim is made about classifications with more
than one interior point, equality polygons, or
polygons lacking polynomial Ehrhart counts.

An independent AI-assisted review reconstructed the geometric and Fourier arguments.
Particular care is required for the exceptional vertical
lower pair, inclusion of \(y=0\) and exclusion of the
base endpoints in the two side counts, removing the
\emph{whole} height after primitive-frequency projection,
and postponing the final extent estimate until after
the large upper block has been controlled.
These are preserved in the proof above.
The finite diagnostic was independently reproduced using
a different exact enumeration and lattice-count method,
with source fingerprints, complete tabulations and
replay logs retained.
Auxiliary Lean 4.19.0 checks cover conditional arithmetic
inequalities under geometric hypotheses and the arithmetic
of specified side cases; the polar identities, character
theory, geometry, and universal polygon theorem are
\emph{not} formally verified in Lean.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT developed the mathematical argument and exact enumerations. Separate AI-assisted reviewers independently checked the proof and reproduced the finite diagnostic. AI tools assisted with the auxiliary Lean arithmetic checks and manuscript preparation. The source package for this manuscript does not include the computational or Lean files.

\section*{Lean companion}
A scoped Lean 4 companion contains 11 named theorem statements. Primitive determinant-chain divisibility and conditional arithmetic bounds are covered; the full polar geometry and nine-point theorem are not formalized. The exact public \href{https://github.com/ZackaryLoevseth/q24-polygon-arithmetic-lean/tree/2e1e18439aada9f293ed186d79fc5155fe02ec1e}{Lean source} and \href{https://github.com/ZackaryLoevseth/q24-polygon-arithmetic-lean/actions/runs/52151870900}{independent mechanical preflight run} are available. This companion verifies only its stated Lean components, not the entire manuscript.

\end{document}